\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1.12in]{geometry}
\usepackage{amssymb,mathtools,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}

\DeclareMathOperator{\intt}{int}
\DeclareMathOperator{\Lip}{Lip}

\allowdisplaybreaks[2]
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\id}{\mathrm{id}}
\newcommand{\sh}{\Sigma}
\newcommand{\wh}{\widehat}
\newcommand{\ii}{\mathrm i}

\newcommand{\Rplus}{{\R_{>0}}}

\title[Weak mixing near a Liouville minimum]{Weak mixing on every small energy surface near a real analytic Liouville elliptic minimum}
\author[ Ian D'Ambrosio]{Ian D'Ambrosio}
\hypersetup{pdfauthor={Ian D'Ambrosio},pdftitle={Weak mixing on every small energy surface near a real analytic Liouville elliptic minimum}}
\date{December 26, 2026}
\makeatletter
\let\origauthors\@setauthors
\renewcommand{\@setauthors}{\origauthors\par\smallskip\centerline{\small Nth Research Collective}}
\makeatother
\address{Nth Research Collective}
\begin{document}
\begin{abstract}
In every dimension $2d\ge4$ we construct real analytic Hamiltonians with a strict elliptic minimum and weak mixing on every sufficiently small positive energy surface.
The frequencies range over a dense $G_\delta$ of Liouville vectors. The Birkhoff normal form is the quadratic part.
Each surface carries exactly $2^d-1$ ergodic probabilities, one for each nonempty set of active oscillators.
We obtain analogous results for the Reeb flow. In dimension four the construction gives real analytic Finsler metrics arbitrarily close to the round sphere.
They have positive flag curvature, weakly mixing geodesic flow and only two prime oriented closed geodesics.
\end{abstract}
\maketitle

\section*{How can a quadratic normal form coexist with weak mixing?}
For two uncoupled oscillators the fraction of energy in the first oscillator never changes.
On a fixed energy surface almost every point lies on a two-dimensional torus.
In our examples only the two extreme fractions still describe invariant circles.
The only other ergodic probability is the smooth probability on the whole surface.
Yet no finite normal form distinguishes the example from the uncoupled system.
The formal change of variables cannot converge.

Fix a rational oscillator. On its energy simplex, repeatedly redistribute
the energy of a pair using the phase of a high harmonic. Averaging over
the initial angles makes a finite sequence of these deterministic
operations act like fresh random exchanges, uniformly even for a
sequence of starting actions tending to a face. A fixed positive probability of making
no change forces every limiting row of the transition law to be stationary.
The stationary laws are precisely mixtures of uniform laws on faces.
A separate rearrangement controls correlations, including those in the
angle along the rational flow.

\medskip
\noindent
Its key feature is a sequence of times $t_n\to\infty$ at which the
flow approaches a sign change, while at $r t_n$ for \emph{every}
fixed $0<r<1$ correlations converge to products. For different
speeds on one shell this separates the fastest motion from all slower
ones. For different shells the rearrangement can be localized in
energy.

\medskip
\noindent
At zero amplitude angles cease to exist. We approximate these operations
by holomorphic symplectic maps on complex cylinders and glue them through
a collar controlled by the single product of the active actions. We cut
off the \emph{inverse} on the input side. The maps may be large, but the
changes of complex structure are summable. The limiting complex structure
makes the Hamiltonian analytic in canonical coordinates.

\medskip
\noindent
The construction uses Katok's periodic approximation of oscillators
\cite{K73} and Berger's change of complex structure \cite{Ber}.
See also the translation by S.~Katok of A.~Katok's 1970 paper \cite{K70}
\href{https://akatok.s3.amazonaws.com/pub/Katok1970-translation.pdf}{\emph{Ergodic flows generated by a system of weakly interacting oscillators}}, including the translator's correction.
An earlier instability claim by B.~Chen also uses a varying complex structure
for an oscillator. All realization and dynamical arguments used here
are proved below.

Two different limits enter the proof. First we choose a finite orbit test on a closed band of positive energies.
We arrange that test in a periodic model and preserve it under subsequent changes.
The bands eventually contain each positive energy of interest.
In contrast, the estimates that give analyticity hold on one fixed complex ball containing the origin from the start.

\section{Results}
Use $\T=\R/2\pi\Z$, $z_j=x_j+\ii y_j$, $I_j=|z_j|^2/2$ and
$\theta_j=\arg z_j$. Write
\[
 \lambda=\tfrac12\sum_j(x_j\,dy_j-y_j\,dx_j)=\sum_j I_j\,d\theta_j,
 \quad \Omega_0=d\lambda,\quad \iota_{X_H}\Omega_0=-dH,\quad
 L_w=\sum_j w_j I_j .
\]
A rotation $R_b$ adds $b$ to the angles. A nonempty set
$S\subset\{1,\dots,d\}$ specifies the symplectic coordinate subspace
$V_S=\{z_j=0\ (j\notin S)\}$. The group of independent changes of
sign of the $z_j$ will act throughout. We write $\sh_{E,S}$ for the
local shell $H=E$ in $V_S$ about zero, and omit $S$ for the full set.
Its microcanonical probability $\mu_{E,S}$ is obtained by normalizing
Euclidean surface measure divided by the length of the gradient of
$H|_{V_S}$. Equivalently disintegrate symplectic volume in $V_S$ with
respect to $dE$. A flow on a probability space is weakly mixing if its
product with itself is ergodic. In particular it is ergodic and has no
nonconstant measurable eigenfunctions in $L^2$.

\begin{theorem}\label{main}
Let $d\ge2$. In any open ball in $\Rplus^d$ there is a rationally
independent vector $\omega$ with $0<|k\cdot\omega|<|k|^{-a}$ for
arbitrarily large $k\in\Z^d$ for every $a>0$, and a real analytic
Hamiltonian $H$ on a neighborhood of $0\in\R^{2d}$ invariant under
the sign changes, with quadratic part $L_\omega$ at its minimum
$H(0)=0$. Its formal Birkhoff normal form is $L_\omega$.
There is $E_*>0$ such that for every $0<E<E_*$ the following hold.
\begin{enumerate}
\item The shells $\sh_{E,S}$ are strictly convex hypersurfaces in
their subspaces. Every invariant probability on $\sh_E$ is a unique
convex combination of the $\mu_{E,S}$. All these measures are ergodic.
For $|S|\ge2$ the flow on $(\sh_{E,S},\mu_{E,S})$ is weakly mixing.
\item The only periodic orbits are the $d$ one-oscillator shells.
They are elliptic and all iterates are nondegenerate transversely.
Every compact minimal set is one of these orbits. There is no
invariant torus of dimension at least two carrying a flow topologically
conjugate to a rationally independent translation.
\item The same measure classification and weak mixing hold for the
Reeb flow of $\lambda$ restricted to each shell, with normalized contact
volume in place of microcanonical volume. Both flows have zero
topological entropy.
\end{enumerate}
\end{theorem}
The Reeb vector on a shell is $X_H/\lambda(X_H)$, computed in the
corresponding subspace. All restrictions agree. Strict convexity near
the minimum gives $\lambda(X_H)>0$ away from zero.
No formal normalizing transformation for these examples can converge,
as proved below.
The normal form itself is a polynomial.

\begin{theorem}\label{geo}
Every $C^\infty$ neighborhood of the round Finsler metric on $S^2$
contains a real analytic Finsler metric of positive flag curvature with
exactly two prime oriented closed geodesics, counted up to time shift.
Its geodesic flow on the unit tangent bundle is weakly mixing for
normalized Liouville measure. Its ergodic probabilities are that
measure and the two periodic measures. The flow has zero topological
entropy. The metrics are allowed to be irreversible.
\end{theorem}
Here analyticity of a Finsler metric is understood off the zero section.
The closed geodesics refer to periodic orbits of the unit speed flow.

A joining of several flows with specified invariant probabilities is a
probability on their product, invariant for the simultaneous flow, with
those marginals. We call a family disjoint in every finite collection
if the only joining of any finite list of distinct members is the
product of their probabilities. A speed $c>0$ replaces the flow at
time $t$ by that at $ct$.

\begin{theorem}\label{families}
The examples in Theorems~\ref{main} and \ref{geo} may be chosen with all
the following additional properties.
\begin{enumerate}
\item For a dense $G_\delta$ set of $\omega\in\Rplus^d$ there is such
an $H$ with that frequency. Put
\[
    D_E=(2E)^{-1/2}\{H<E\},\qquad
    D_0=\{2L_\omega<1\},
\]
using the local component. These strictly convex domains form a real
analytic family in $0\le E<E_*$. Each open $D_E$ is symplectomorphic
to the fixed open ellipsoid $D_0$. For $E>0$ the boundary Reeb flows
for $\lambda$, with contact probabilities, are disjoint in every
finite collection. The same holds for the original Hamiltonian flows
with microcanonical probabilities on the different positive shells.
The closures of any two distinct domains, including the ellipsoid,
are inequivalent as symplectic manifolds with boundary.
\item In Theorem~\ref{geo} there is a real analytic family of such
metrics $F_E$, $0<E<E_*$, all in the given neighborhood, with
identical prime lengths $2\pi/\omega_1,2\pi/\omega_2$ and mutually
symplectomorphic open unit cotangent disk bundles. The unit speed
geodesic flows with Liouville probabilities are disjoint in every
finite collection.
\item Each disjointness assertion above holds even for the family
indexed by \emph{all pairs} $(E,c)$ of positive energy and positive
speed. Thus different speeds at the same energy are included. In
particular no two different metrics in the family have measurably
isomorphic geodesic flows, even after arbitrary constant positive
changes of speed.
\item Even if one requires joint invariance only under the simultaneous
time-one maps at these speeds, the only joining is the product.
Within each family the Koopman operators of these maps for distinct
$(E,c)$ have mutually singular maximal spectral types on mean-zero
$L^2$. Here a Koopman operator acts by composition with the map.
\end{enumerate}
\end{theorem}
Here the interior symplectomorphisms are smooth. We make no regularity
assertion about them at the boundary. The analytic dependence of
domains refers to their radial functions.

\subsection*{Which tori are excluded?}
Fayad and Krikorian \cite[Question 22]{FK} ask:
\begin{quote}
Give an example of an analytic Hamiltonian that has a non-resonant (Liouville) elliptic equilibrium that is not is accumulated by a set of positive measure of KAM tori.
\end{quote}
We retain the repeated word. Their definition reserves KAM tori for Diophantine frequencies.
On that reading a linear oscillator with rationally independent Liouville frequency already suffices.
Indeed, on a torus with dense orbits all actions are constant.
Its image must be the whole product of the circles with nonzero action, by density of the linear orbit there.
For a full-dimensional torus the frequency in any other translation coordinates differs by an integral unimodular matrix.
To see this, lift the conjugacy to a linear map plus a bounded periodic function.
Divide its conjugacy equation by time and pass to infinity.
Such a matrix preserves the Liouville property. Products missing a circle lie in a finite union of null coordinate planes.

The substantive question allows quasi-periodic tori of \emph{any} frequency.
Theorem~\ref{main} excludes even one such torus of dimension at least two sufficiently close to the minimum.
Indeed the Hamiltonian is constant on it by density. This does not address Diophantine equilibria.

\subsection*{Earlier constructions}
Katok's smooth oscillator example \cite[Theorem B]{K73} already has ergodicity on every positive level.
Part B.3 gives a time-preserving conjugacy between levels. It transports one smooth probability to the other by equivalence and ergodicity.
Its graph therefore gives a nonproduct joining, in contrast to our conclusion at equal speeds.
Katok's smooth ergodic perturbation on the sphere retains the two oriented closed geodesics \cite[p.~142]{Zil}.
Burns and Gerber \cite{BG} obtained analytic Bernoulli geodesic flows on the sphere.
Their construction retains the closed cap boundaries, with both orientations.
Here we require analytic regularity, weak mixing and just three ergodic laws at the same time.
Fayad and Saprykina \cite{FS} constructed smooth equilibria with no
positive measure of surrounding tori. See also \cite{AK,FaKa,LRS} for
periodic approximation and invariant measures in related settings.
Fayad's analytic instability results \cite{F} concern escape near
indefinite quadratic forms. The analytic instability claims
of B.~Chen in Physics Commons \cite{PC,PCa}
\href{https://github.com/OpenRSI-Foundation/physics-commons/issues/2898}{issue 2898 (PC-4683)} and
\href{https://github.com/OpenRSI-Foundation/physics-commons/issues/2730}{issue 2730 (PC-701)} are relevant to the method.
The former concerns convergent Birkhoff normal form, the latter two degrees of freedom.
In particular the use of
action and angle shears, a product cutoff at the polar divisor
and a varying complex structure for escape was described in the
\href{https://github.com/bochencs/pc4683-analytic-lyapunov-instability-birkhoff}{proof accompanying issue 2898}.
Here the analytic step must approximate arbitrary smooth resonant
operations on the entire real band, including a prescribed transition
to the identity. The collar approximation of generators and the
input-side inverse flow in Section~\ref{realization} give that control. We use none of these claims as lemmas.
The issue here is how to control all invariant measures and all energies
inside a potential well. The proofs of the analytic step and of the
two approximation properties are independent of any unpublished result.

Farr\'e and Fayad \cite[Sections 3.3 and 4]{FF} discuss Eliasson's
question about convergence of the normal form in a nonintegrable system
and solve its invariant-torus version. The examples here give the
elliptic equilibrium case at a positive definite minimum, with no
additional meromorphic first integral. The distinction between
convergence of the series and convergence of a normalizing map will
matter. Delaporte \cite{Del} reports analytic surface maps with only
three ergodic measures. Theorem~\ref{geo} concerns continuous time and
requires controlling the speed along the flow as well as the space of
orbits. In symplectic topology, the loss of boundary data in passing
to an open domain is known \cite{EH,ABE}. In particular \cite[Appendix
A]{ABE} gives a smooth domain symplectomorphic in its interior to an
ellipsoid in four dimensions with a dense characteristic on its
boundary. See also Bai's recent interior equivalence claim for
controlled limits in \cite{Bai},
\href{https://github.com/OpenRSI-Foundation/physics-commons/issues/6293}{Physics Commons issue 6293 (PC-6267)}.
We consulted these public proof claims on December 26, 2026.
Theorem~\ref{families} distinguishes
a continuum of analytic boundaries of one open symplectic manifold
by their joinings. For other disjointness results compare
\cite{KLU,Ku} on parabolic flows and on powers of smooth maps.

\section{The analytic realization step}\label{realization}
A \emph{block} on an active set $S$ acts only on the coordinates in $S$
and is independent of the rest. On its real active space work first
where all actions are positive. A target block is a finite composition
of time-one maps of smooth Hamiltonians compactly supported in this
open set, invariant under sign changes and under $R_{tw}$ for every
$t\in\R$. The identity is understood across the omitted planes.
The inverse of a target block is again a target block.

Complexify the Cartesian variables $x_j,y_j$ independently, and put
$z_j=x_j+\ii y_j$, $b_j=x_j-\ii y_j$. In the complexification
$b_j$ is independent of $z_j$. Where $z_j b_j\ne0$ use the local
biholomorphism
\begin{equation}\label{polar}
       J_j=z_j b_j/4,\qquad e^{\ii\phi_j}=z_j/b_j.
\end{equation}
On the real locus this is $J_j=I_j/2$, $\phi_j=2\theta_j$.
It quotients out the signs. The form $\sum dJ_j\wedge d\phi_j$
pulls back to $\sum dx_j\wedge dy_j$, by direct differentiation.
In the target we allow the entire cylinder
\[
 \mathcal C_s=(\C/2\pi\Z)^s\times\C^s,\qquad
 \Omega_c=\sum_{j=1}^s dJ_j\wedge d\phi_j,\qquad s=|S|,
\]
including $J_j=0$ with finite angle. Complex conjugation on the original
coordinates induces $(\phi,J)\mapsto(\bar\phi,\bar J)$.
No complex inverse of \eqref{polar} at zero action will be required.
\subsection{A localized word in complete shears}
Write $u(J)=\prod_{j=1}^s J_j$. The notation $C^r$ on a compact set
refers to all ambient derivatives through order $r$.

\begin{lemma}\label{word}
Suppose $F$ is a smooth Hamiltonian on $\T^s\times\Rplus^s$ with compact
support there and invariant under $\phi\mapsto\phi+2tw_S$.
Extend it by zero to the real cylinder. Fix a large real box
$|J|\le L$, enlarged to include the support with room to spare.
There is a sufficiently small $\delta>0$, which may be taken arbitrarily
small, with the following property. For any finite $B$ and finite $r$,
the flow of $F$ for $0\le t\le1$ can be approximated arbitrarily closely
on the real box by paths $A_t$ of entire holomorphic symplectic
automorphisms of $\mathcal C_s$, starting at the identity, real on the
real cylinder and preserving $w_S\cdot J$. Simultaneously the paths are
arbitrarily close to the identity on
\begin{equation}\label{collar}
       |J|\le L,\qquad |u(J)|\le 4\delta,\qquad
                    |\Im\phi|\le B .
\end{equation}
The Hamiltonians generating the paths can be taken arbitrarily close
to $F$ on the real box and to zero on \eqref{collar}. These estimates
hold in spatial $C^r$ uniformly in time, also for the inverse paths with
their generators (target generator $-F$).
\end{lemma}
\begin{proof}
The support lies in a smaller positive rectangular box. Fourier
truncation in the angles converges with all required derivatives.
Only frequencies $k$ with $k\cdot w_S=0$ occur. We need the following
factorization for each nonconstant Fourier coefficient $a$ (take real
sines and cosines). With $D_k=k\cdot\nabla_J$, write
\begin{equation}\label{factor}
                      a=\sum_\ell(D_k g_\ell)(D_k h_\ell)
\end{equation}
with smooth primitives of compact support in the positive orthant.
All primitives can be supported in one fixed bounded subset bounded away
from the boundary of that orthant, independently of the modes used.
Indeed partition $a$ by a fixed finite partition in small balls about
its support, treating each summand separately. In coordinates
$(t,y)$ along the unit vector $k/|k|$ and its orthogonal complement,
put each ball in a short cylinder with two extra disjoint end slabs
on one side, still within a slightly larger positive ball.
Take the summand and a cutoff equal to one on its support as the two desired
derivatives before correction, both supported in the central cylinder.
For each subtract its line integral times a smooth unit-integral bump
in its own extra slab. The product is unchanged. Integrate from
$-\infty$ and divide by $|k|$. The ball enlargement can be chosen
uniformly over directions.

Any such primitive $g$, and likewise the constant Fourier coefficient,
can be approximated in arbitrarily high finite order on the real box by
real polynomials $G(J)$ simultaneously arbitrarily small with their
derivatives on \eqref{collar}. First approximate $g$ on the real box by
a polynomial $P$ with derivatives, for instance by convolution of its
compactly supported extension with a Gaussian and Taylor truncation.
Multiply $P$ by a univariate polynomial in $u$. On an interval
$[-M,M]$ covering the real product range this polynomial should approximate
a smooth cutoff zero for $|u|\le 6\delta$ and one near the product range
of all supports. It should also be small throughout $|u|\le4\delta$
in the complex plane. Choose $\delta$ using the common support bound.

We give an elementary way to make this polynomial. Take $\delta$ so small that every support product exceeds $12\delta$.
Choose the cutoff $\rho$ above with compact support in $(11\delta,\infty)$, equal to one near all support products.
For $m>0$ consider the entire function
\[
 r_m(z)=\sqrt{m/\pi}\int_{\mathbb R}\rho(v)e^{-m(z-v)^2}\,dv .
\]
On the real line this tends to $\rho$ with every fixed number of derivatives, by moving derivatives onto $\rho$ and using uniform continuity.
For $|z|\le5\delta$ and $v$ in the support, $\Re (z-v)^2\ge(6\delta)^2-(5\delta)^2=11\delta^2$.
Thus the same derivatives tend uniformly to zero there. For fixed large $m$ truncate the Taylor series on a larger disk covering both compact sets.
The coefficients are real. The chain and product rules now give the assertion since $P$ was fixed first.

For $C(\phi)=\cos(k\cdot\phi)$ or $\sin(k\cdot\phi)$, use the Hamiltonian
\[
 -\epsilon^{-2}\big[
 C(\phi+\epsilon\nabla(G+H))-C(\phi+\epsilon\nabla G)
 -C(\phi+\epsilon\nabla H)+C(\phi)\big],
\]
where $G,H$ approximate $g,h$. Its limit as $\epsilon\to0$ is
$C(\phi)D_kG\,D_kH$, with derivatives on both compact sets.
Each summand has complete holomorphic Hamiltonian flow, since it is
a constant times an angle Hamiltonian conjugated by the complete twist
$(\phi,J)\mapsto(\phi+\epsilon\nabla P(J),J)$.
The angle flow just translates the actions by a multiple of the angle
gradient. The constant mode also has a complete twist flow. All these
maps preserve $w_S\cdot J$ and commute with complex translations
of $\phi$ along $w_S$. This supplies a finite sum $F_*=\sum_{j=1}^b F_j$
of complete Hamiltonians arbitrarily close to the desired functions on
both sets, including as many extra derivatives as needed.

For precision about paths, take
\[
          A_t=(\Phi_{F_b}^{t/N}\circ\cdots\circ\Phi_{F_1}^{t/N})^N .
\]
All approximations above can be made with a buffer in the box and angle
bounds and with $4\delta$ replaced by $9\delta/2$. The flow of $F_*$
stays in these buffers for the stated times by continuous dependence
on the real box and smallness on the complex collar. On compact
neighborhoods of these trajectories one step of the displayed splitting
differs from the time-$t/N$ map of $F_*$ by $O(N^{-2})$ in each
fixed derivative order, by Taylor expansion. First derivative norms of
the one-step maps are at most $1+C/N$, and the higher derivatives
are $O(1/N)$. Iteration gives an $O(1/N)$ error by the geometric sum,
first for values, then for each successive derivative by the chain rule.
The same proof works for the inverse word, and all partial words stay
in the enlarged domains for large $N$.

For the normalization of the Hamiltonian, the generator of a product
is the sum of the individual generators composed with the inverses
of the factors on their left. Here each is $F_j/N$. Group terms by
complete cycles. Within a cycle the inverse arguments differ by
$O(1/N)$ in any fixed order, so replacing them by the common argument
from the complete cycles to the left costs $O(1/N)$ in the total sum.
The latter arguments are within $O(1/N)$ of the inverse flow of $F_*$
at the corresponding times. Since $F_*$ is conserved this gives
$F_*+O(1/N)$, with the same conclusion for the inverse and $-F_*$.
All generators remain invariant under complex translations along $w_S$.
\end{proof}

\subsection{Cutting on the input side}
Fix a closed complex Cartesian ball $D$ about zero, working on a
neighborhood of it. Denote by $D^\times$ its part where $\prod z_j b_j$
is nonzero. Initially the chart $P$ on that part is \eqref{polar} on all
coordinates. At each finite stage $P$ will be a smooth local
diffeomorphism into $\mathcal C_d$ commuting with conjugation and invariant
under sign changes. Its real restriction in these coordinates is the polar
projection after a sign-equivariant smooth real symplectomorphism $h$,
initially the identity. We keep the following property on $D^\times$.
\begin{quote}
All output actions are bounded. Near each missing divisor $z_j b_j=0$
the $j$th pair is unchanged and the other outputs there are independent
of the $j$th pair. Away from its own divisor each output angle has
bounded imaginary part on sets $|z_j b_j|\ge c>0$.
\end{quote}
Here unchanged means equal to the original polar coordinates.
In the independence assertion all maps can locally be written on the
remaining variables, extending in those variables wherever their own
coordinates are defined. Thus the actions, the pulled back complex
structure $\mathcal J=P^*\mathcal J_c$ and $\Omega=P^*\Omega_c$ extend
smoothly over $D$. This follows at an intersection of divisors by
keeping the original Cartesian coordinates for the missing factors.
These extensions, as well as the stated property, will also follow
directly by keeping track of the finite sequence of blocks.

We record the widths needed for this induction. Write $q_j=z_j b_j/4$.
After $n$ individual operations keep positive numbers $a_{n,j}$, initially one.
For any index set $T$, on the intersection of $|q_j|<a_{n,j}$ for $j\in T$ the original polar factors on $T$ split off.
The remaining map uses only the other variables. It is the composition obtained by deleting the operations meeting $T$.
This assertion concerns germs. Setting the missing pairs equal to zero stays in the ball.
In particular at an intersection use Cartesian pairs for the missing factors and cylinder outputs for the rest.
These are local coordinates since the remaining maps are local diffeomorphisms.

\begin{lemma}[Realization of one step]\label{step}
Let $P,h$ be as above, resulting from finitely many steps. Let $g$ be
a target block or a finite product of them, all for the same $w$.
For any finite order and arbitrarily small positive tolerance one can
replace $P,h$ by $P',h'=g'h$ with the same properties, such that
\begin{enumerate}
\item $g'$ approximates $g$ to the requested order on prescribed real
compact sets, preserves $L_w$ and is sign-equivariant and symplectic.
Each of its active factors equals the identity near every missing active
coordinate and outside a bounded set in its active space.
\item $2w\cdot J(P')=2w\cdot J(P)$ on $D$.
The changes in $\mathcal J,\Omega$ are smaller than the tolerance on $D$
in the requested order.
\end{enumerate}
The real maps preserve every $V_S$ and restrict there to symplectomorphisms.
\end{lemma}
\begin{proof}
It suffices to treat a single autonomous block on $S$. Use
Lemma~\ref{word} for its descended Hamiltonian. Take $L$ so large that
the projected complex input actions have norm below $L/4$ and the
real support is well inside $|J|<L/4$. After choosing $\delta$, the
projected complex inputs with $|u|\ge\delta/2$ have bounded imaginary
angles.
More explicitly, put $M_n=1+\max_{j,D}|J_j(P)|$ and $s=|S|$.
For $j\in S$ set
\[
 a_{n+1,j}=\min\{a_{n,j},\delta/(2M_n^{s-1})\}.
\]
Leave the other widths unchanged. In any one of these active strips the old action is exactly $q_j$.
Hence $|u|<\delta/2$. The update below is the identity there.
If $T$ misses $S$, the update acts only on the remaining variables.
This proves the induction once the update is constructed, including at multiple intersections.
No positive lower bound on the widths as $n$ tends to infinity is needed.

On the compact set $K$ in $D$ defined by $|u|\ge\delta/2$ using the extended actions, every active original divisor is excluded.
The active projection $Q$ of $P$ is smooth near $K$ by the splitting at inactive divisors.
Choose the imaginary angle bound $B$ with a unit margin on this compact set.
A zero of an intermediate action away from its original divisor requires no new polar inverse.
If that action is active the point is outside $K$.

Here are details of the cutoff. Write $G_t$ for the holomorphic
Hamiltonian of the inverse path $A_t^{-1}$. Take a smooth real
conjugation-invariant function $\chi(J)$ equal to one for
$|u|\le 3\delta/2$ or $|J|\ge 3L/4$, zero for $|u|\ge 2\delta$ and
$|J|\le L/2$. Use the flow $B_t$ of
\[
              \chi(J)\Re G_t(\phi,J)\quad\text{for }\Re\Omega_c .
\]
Only germs along the real box and along the specified complex inputs
are needed. This real symplectic form is nondegenerate, and the
Hamiltonian field of $\Re G_t$ is the underlying real field of the
holomorphic motion. Conjugation preserves this cutoff system and its
real restriction is the ordinary real Hamiltonian flow.
Both real and imaginary parts of $w_S\cdot J$ are preserved, since
their fields are translations in the real and imaginary angle directions
along $w_S$, up to sign. Both leave the cutoff Hamiltonian invariant.

For real inputs $\delta\le |u|$, $|J|\le 7L/8$, the cutoff vector field
is arbitrarily small with derivatives. Where the cutoff can be nonzero
the target $F$ vanishes on a neighborhood, and the generators approximate
$-F$ there. On the complex inputs with $\delta\le |u|\le 5\delta/2$
it is also arbitrarily small, by the collar estimate. Thus the solutions
through time one exist on neighborhoods of these compact input ranges,
with $B_t$ arbitrarily close to the identity by finite-time ODE estimates.
For complex inputs with $|u|>5\delta/2$ inside $|J|<L/4$, $B_t$ is
the identity. Define the update to be $A_t B_t$ on the indicated input
ranges, and the identity for $|u|<\delta$ or, on the real cylinder,
$|J|>7L/8$. The formulas agree on open seams. In fact near $|u|=\delta$
and near the real outer seam, $A_t^{-1}$ is so close to the identity
that its trajectories remain where $\chi=1$, hence $B_t=A_t^{-1}$
there by uniqueness. No equation has to be solved at unbounded imaginary
angle near a missing coordinate. The definitions around the real and
complex inputs agree on their overlap.

Here are the tensor estimates in Cartesian coordinates. Put $R=\Re\sum_j dx_j\wedge dy_j$ on the complex ball viewed as a real manifold.
In each pair this is $d\Re x_j\wedge d\Re y_j-d\Im x_j\wedge d\Im y_j$, so it is nondegenerate.
Both motions preserve the real part of the cylinder form. The polar formula and continuity thus give
\[
  \Re\Omega=R,\qquad R(\mathcal J v,w)=-\Im\Omega(v,w)
\]
at every step. The second identity follows by taking real parts in $\Omega(\mathcal J v,w)=i\Omega(v,w)$.
It suffices to estimate the change of the form.

Write $\sigma$ for the active cylinder form. On $K$ the change is exactly
\[
  Q^*(B_1^*\sigma-\sigma).
\]
Indeed the inactive terms cancel and $A_1$ preserves $\sigma$.
For $\delta/2\le |u|\le\delta$ the collar estimate keeps the inverse path where $\chi=1$, so the same formula gives zero there.
At inactive divisors use continuity. Outside $K$ the change vanishes locally.
In angle lifts the coefficients before pullback are entries of $(DB_1)^t\sigma DB_1-\sigma$ with real derivatives.
For an order $r$ estimate request order $r+2$ on the generators.
The cutoff vector field is then small through order $r+1$ on the transition region.
Differentiating its flow equation successively gives the same smallness for $B_t-\id$ through order $r+1$.
Each variation has the same linear part and higher variations have small forcing by the preceding orders.
The bounds on $Q$ through order $r+1$ on a finite cover of $K$ are fixed before approximation.
This proves the desired estimate without a bound on derivatives of the entire word away from the collar.
The update is a local diffeomorphism. Its active outputs on $K$ are bounded by compactness, and off $K$ it changes nothing.

On the real positive cylinder the update is symplectic, close to the
desired path, and equal to the identity off a compact subset of the
positive cylinder. Positivity follows by closeness on the compact
region of possible change, whose target images have actions bounded
away from zero. It is a global diffeomorphism there, being a proper
local diffeomorphism of degree one by the compactly supported isotopy.
Lift this isotopy starting at the identity through the sign cover.
The lift commutes with the signs, extends by the identity across
the missing planes and is as close as desired to the given real
path by smooth lifting on compact subsets. Commutation with the
signs preserves the fixed subspaces, as does the inverse. Restrict
the symplectic identity to each. Composing finitely many updates,
choosing their errors successively, proves the lemma.
\end{proof}
\subsection{Passing to analytic coordinates}\label{limit}
Use only active sets of size at least two. A model at any finite stage is
\[
             H_n=L_{w_n}\circ h_n,\qquad
             \wh H_n=2w_n\cdot J(P_n).
\]
The second function restricts to the first on the real ball. It is
holomorphic for $\mathcal J_n$ since this holds off the divisors and the
Cauchy--Riemann equation extends by continuity. Likewise $\Omega_n$ is
closed and of type $(2,0)$. The conjugation is antiholomorphic and
pulls $\Omega_n$ back to its conjugate. On real tangent vectors to the
real locus, $\Omega_n=\Omega_0$ there.

An update preserving the current frequency Hamiltonian changes
$\wh H_n$ by zero. Changing the frequency to $w'$ afterwards changes
it by $2(w'-w_n)\cdot J(P_{n+1})$, arbitrarily small in any specified
finite norm for $w'$ sufficiently close. The new actions are fixed
smooth functions at this point. A small change of frequency before
the step is also possible, using the old actions. Thus we can arrange
$C^\infty$ convergence of $\wh H_n,\mathcal J_n,\Omega_n$ on $D$,
with the last two limits as close to the initial tensors in $C^0$ as
desired, by imposing summable bounds in increasing orders.
On the real side we may simultaneously require $C^\infty$ convergence
on compact sets of the global models. Each block acts compactly in its
active variables, with all other coordinates unchanged. At a finite stage
each component of $h_n$ is its original component plus a bounded smooth
function with bounded derivatives. More particularly each difference
$I_j\circ h_n-I_j$ has bounded derivatives of every order, including
order zero, by telescoping the changes in that action block by block.
Consequently small frequency changes can also keep the real Hessians
globally uniformly positive, by a summable bound on the sup norm of
their changes starting from a positive oscillator. The same bounds
can be applied to the Hessians of all restrictions.

The limiting complex structure $\mathcal J$ is integrable. Its square is
$-\id$ and its Nijenhuis tensor vanishes by $C^1$ convergence, so apply
the smooth Newlander--Nirenberg theorem in the form of \cite[Theorem 1.1]{Street}.
Indeed the $-i$ eigenbundle has complex rank $2d$, is complementary to its conjugate and is involutive.
For the last assertion project any two smooth fields with $(1+i\mathcal J_n)/2$ for the finite structures.
Their bracket lies in the projected bundle. Pass to the limit in this identity.
Thus the intersection rank is zero and the smooth case gives a single complex chart through the origin.
The limit $\wh H$ is holomorphic by its differential equation. The
closed limiting form $\Omega$ of type $(2,0)$ is holomorphic since its
$\bar\partial$ vanishes. It is nondegenerate by closeness, and the
reality and sign symmetries persist. The real locus is real analytic
in the resulting coordinates. Explicitly, choose holomorphic coordinates
with prescribed standard differential at zero, since $\mathcal J$
is standard at zero. Average with the conjugates of their compositions
with the real involution, then average equivariantly over the finite
sign group. The differential is unchanged, so these are still coordinates,
and the involution is ordinary conjugation. The real restriction of
$\Omega$ is a real analytic symplectic form with standard value at zero.
Apply the local analytic Darboux argument equivariantly. For the
difference from the constant form use the primitive from radial
homotopy, which vanishes to second order and is sign-invariant.
Contract its negative with the inverse of the straight-line path of
forms to obtain the Moser field. Its flow through time one is analytic
on a smaller neighborhood, tangent to the identity and equivariant.

Thus the limiting smooth real Hamiltonian is carried by a smooth
symplectic change tangent to the identity to a real analytic
Hamiltonian in standard coordinates, preserving all $V_S$.
Before this last change every finite model agrees with $L_{w_n}$
on a neighborhood of the union of the individual oscillator axes
on each compact set. Each block sees at least one zero active action
there. Hence all the limiting jets on those axes are the jets of
$L_\omega$ when $w_n\to\omega$. In particular the Taylor series of
the final change of coordinates exhibits a formal symplectic
conjugacy to $L_\omega$. At a rationally independent vector the
nonresonant Birkhoff normal form is unique. At the first differing
homogeneous order the change of Hamiltonian is a bracket with
$L_\omega$, whose angular average is zero, whereas a polynomial in
the actions equals its own average. In this argument any earlier
generators commuting with $L_\omega$ may be removed by their
formal flows. Equivalently the exhibited conjugacy already gives
a Birkhoff normalization with no higher terms.

\section{Energy exchange as a Markov operator}\label{kernel}
For a positive frequency $w$ write
\[
    E=L_w,\qquad a_i=w_i I_i/E,\qquad
    \Delta=\{a_i\ge0,\ \sum_i a_i=1\}.
\]
We use $a$ only for $E>0$. On the shell of $L_w$ the conditional
measure is uniform on $\Delta$ times normalized Haar measure of the
angles, by the linear action change and disintegration of
$\prod_i dI_i\,d\theta_i$. On a coordinate face $\Delta_S$
the same assertion holds with its own relative volume probability
$m_S$ and angles in $S$. A continuous observable has a continuous
representative on the closed simplex times the angular torus,
independent of angles at zero actions.

Here is a way to redistribute the energy that also controls all
possible exceptional invariant probabilities. On
$\T\times[0,1]$ with coordinates $(\psi,v)$ and form $dv\wedge d\psi$
take the time-one map of
\[
            \epsilon\,v(1-v) f(\psi).
\]
Choose $f$ smooth periodic, zero on a nonempty interval and with
$f''$ strictly positive on a second closed interval of positive length.
The number $\epsilon>0$ is sufficiently small. With $\psi$ uniform,
the new $v$ defines a transition $Q(v,\cdot)$. Its endpoints are fixed,
interior points stay interior, and uniform measure is invariant by
area preservation. It has a fixed positive probability of no change.
On the interior it also has a component of fixed positive mass with
density on an interval. In fact for $r=\log(v/(1-v))$ the equations give
$\dot r=-\epsilon f'(\psi)$ and
$\dot\psi=\epsilon(1-2v) f(\psi)$.
Thus
\[
          \partial_\psi r(1)=-\epsilon f''(\psi(0))+O(\epsilon^2)
\]
uniformly in $r(0)$, with the derivative taken in the initial angle.
We can and do choose the interval of positive $f''$ around a zero
of $f'$ in its interior. The range on that interval then includes a
fixed neighborhood of $r(0)$, with lower bounded transition density
there in the $r$ coordinate. Such an $f$ is obtained by cutting off
a quadratic away from its minimum.

For a pair $i,j$, hold $a_i+a_j$ fixed and apply $Q$ to
$v=a_i/(a_i+a_j)$, leaving a zero pair unchanged. Call this operator
$P_{ij}$. It is Feller (it takes continuous functions to continuous
functions), and every $m_S$ is stationary, by conditioning on the
other entries. Fix one cycle through all unordered pairs in a fixed
order. Write $P$ for the transition of that full cycle.
\begin{lemma}\label{lazy}
The stationary probabilities of $P$ are exactly the convex combinations
of the $m_S$. For any finite collection of continuous tests on $\Delta$,
the vectors of their integrals against $P^n(a,\cdot)$ tend uniformly
in $a$ to the convex hull of the corresponding face vectors, in the
sense of distance to this hull.
\end{lemma}
\begin{proof}
The relative interiors of the faces partition $\Delta$ into invariant
sets between which there are no transitions. Fix one of dimension
at least one and work there. From every starting point a component
of the one-cycle law of mass at least $c_d>0$ is absolutely continuous
with respect to relative volume. Indeed choose one pivot in the face.
At its pairs with the other active entries use the interval of angles
just specified, and at all other pairs use the interval of no change.
The successive new nonpivot entries depend triangularly on the chosen
angles, with nonzero diagonal derivatives. These entries are coordinates
on the face. The component also has positive density on a neighborhood
of the starting point, by choosing the angles that make no change
in each of these ratios and applying the inverse function theorem.

An absolutely continuous input remains absolutely continuous by
stationarity of $m_S$. Thus the singular mass of a stationary law is
at most $(1-c_d)$ times itself and is zero. Write its density as $b$.
For the stationary chain with marginal $m_S$, the conditional expectation
of $b(a_0)$ given $a_1$ equals $b(a_1)$. Jensen's inequality for the
strictly convex function $x\mapsto\sqrt{1+x^2}$ is an equality after
integration. Hence $b(a_0)=b(a_1)$ almost surely. It follows that
$b$ is constant almost everywhere on the relative interior. To detail
the local argument, near any given interior point the triangular
construction supplies positive density on a product neighborhood
of the point with itself by the inverse function theorem with parameters.
Fubini makes $b$ constant a.e. there, and overlapping neighborhoods
and connectedness give a single constant. Vertices are immediate.

Finally $P=c\,\id+(1-c)R$ for a Markov operator $R$, $0<c<1$, by
using the interval of no change at every pair. The norm on continuous
functions of $P^{n+1}-P^n$ is $O_c(n^{-1/2})$. Expand the binomial
and use the sum of absolute first differences of its probabilities,
which is twice their maximum by unimodality, then use Stirling's
formula. Every weak limit of $P^{n_j}(a_j,\cdot)$ as $n_j\to\infty$
is consequently stationary by the Feller property. Compactness proves
the uniform assertion. This last argument allows initial actions that
approach the boundary at arbitrary speeds.
\end{proof}

\subsection{Deterministic implementation}
We will test whole tori of angles with \emph{fixed} initial actions.
The next lemma realizes the preceding randomization by deterministic
motions. Throughout a band means $0<E_0\le E\le E_1<\infty$.

\begin{lemma}\label{rand}
Fix positive rational $w$ and a band. Given a finite list of pair
updates and finitely many continuous functions of $(E,a)$, a product
$B$ of target blocks preserving $L_w$ can make the averages of these
functions after $B$, over uniform initial angles, arbitrarily close to
their expectations after the listed transitions, uniformly over the
band and all initial $a$. The active blocks have size two.
\end{lemma}
\begin{proof}
For a pair let $e=w_i I_i+w_j I_j$ and choose a primitive two-entry
integer vector $k$ with $w_i k_i=-w_j k_j=b>0$.
Use the real Hamiltonian
\begin{equation}\label{pair}
      \frac{\epsilon e}{2Nb}\,\chi(e)\,A(v)\,
              f(2N k\cdot\theta),\qquad v=w_i I_i/e ,
\end{equation}
where $N$ is a positive integer, $\chi$ cuts off only small and
large $e$, and $A(v)$ is $v(1-v)$ cut off near $0,1$.
This is a target block. The pair energy is fixed. With $\psi=2Nk\cdot
\theta$, one has $\dot v=-\epsilon\chi A f'$ and
$\dot\psi=\epsilon\chi A' f$. The cutoff transition on the simplex
therefore converges on continuous tests uniformly to $P_{ij}$.
Indeed a pair of small $e$ contributes at most $e/E_0$ to total share.
For the endpoint cutoff take $A=v(1-v)\eta(r)$ with $r$ the log ratio
above and $\eta$ equal to one on an expanding interval, vanishing
outside a slightly larger one with uniformly bounded derivatives.
Since $|\dot r|\le C\epsilon$, the changed outputs are uniformly near
the corresponding endpoint. A fixed finite composition inherits this
approximation by telescoping on the continuous tests obtained from
the remaining transitions, also allowing $E$ as a constant parameter.

Fix the cutoffs. We explain why choosing successive harmonics large
realizes the list. On the action-angle space, retaining even the
angles of zero coordinates as dummy variables, the angular part of
one update has the form
\[
        \theta\longmapsto\theta+N^{-1}D(I,2Nk\cdot\theta).
\]
For fixed cutoffs $D$ is smooth with bounded derivatives on our band.
At fixed $I$ the angular derivative of this map is invertible uniformly
in $N$. In fact the determinant of the rank-one update is
$\partial\psi(1)/\partial\psi(0)$ at fixed $v,e$.
It is $1+O(\epsilon)$ uniformly in the cutoffs just chosen. In
$(r,\psi)$ the vector field has uniformly bounded first derivatives
times $\epsilon$, since $A'=(1-2v)\eta+\eta'$.
The derivative in $I$ of the angular increment at fixed angles is
$O(1/N)$ for the fixed cutoffs.

Inductively the projection to the current angles from the initial
angles on each initial torus is a diffeomorphism. Indeed for the next
step its derivative is the product of the two invertible angular
derivatives plus an error $O(1/N)$ times the already fixed derivative
of the current actions. All bounds are uniform by compactness.
A local diffeomorphism of the angular torus homotopic to the identity
has degree one and is a diffeomorphism. Start with the identity.

In the integral before each step we can now change variables to the
current angles. The density and the current actions are continuous
functions of these angles and of the initial parameters, independent
of the next $N$. For any continuous function of them and one more
angle, substitution of $2Nk\cdot\theta$ for that angle converges in
the integral to independent uniform averaging, uniformly in the
parameters. Approximate by a finite Fourier sum in both angular
variables with continuous parameter coefficients. All nonzero
frequencies of the new angle then disappear exactly for large $N$.
Apply this estimate at each step to the test functions already averaged
by the remaining cutoff kernels. Summing the errors proves the lemma.
\end{proof}
\section{Separating correlations, including the angular direction}\label{mix}
Work on one active space with $s\ge2$ coordinates, relabeled
$1,\ldots,s$. Let $m$ be uniform probability on its energy simplex.
Write $\nu$ for $m$ times angle probability. The same normalized
coordinates are used throughout a band.
\begin{lemma}\label{corr}
Suppose a finite list of functions on the band is of the form
\[
       U(E,a,\theta)=\sum_{|k|\le M} U_k(E,a)e^{\ii k\cdot\theta}
\]
with continuous coefficients. Suppose $w$ is positive rational and
$l\cdot w\ne0$ for all integer $0<|l|\le 2M$.
Given $\eta>0$ and $0<\delta<1/2$, there are a target block $B$
preserving $L_w$ and $b\in\pi\Z^s$ such that for
$T=B R_\beta B^{-1}$ and every pair from the list,
\begin{equation}\label{corrtest}
  \left|\int U\,\overline{V\circ T}\,d\nu
          -\int U\,d\nu\,\overline{\int V\,d\nu}\right|<\eta
\end{equation}
uniformly on the band and simultaneously for
\[
        \beta=r b+\sigma w,\qquad
        \delta\le r\le 1-\delta,\quad \sigma\in\R .
\]
The rotation $R_b$ is a sign change. The block has
$B^*\lambda=\lambda$ on a neighborhood of the band in the active space.
Its energy cutoff may be supported in any prescribed slightly larger
open band.
\end{lemma}
\begin{proof}
Write $w=\gamma p$ with $p$ primitive integral and $\gamma>0$.
Choose a unimodular integer matrix $A$ with $Ap=e_1$ by the Euclidean
algorithm. In the doubled angle coordinates of \eqref{polar} put
\[
    (\tau,\psi)=A\phi,\qquad (J_0,Y)=A^{-\mathsf T}J,\qquad
    E=2\gamma J_0,\qquad y=Y/E .
\]
The new actions and angles are canonical before dividing by $E$.
The variable $y$ ranges over a bounded simplex $D_1$ affinely
equivalent to the energy simplex. The variables $(\psi,y)$ have
uniform product distribution, denoted by $\nu_0$. The angle map
is a surjective torus homomorphism preserving normalized Haar
probabilities, and the action map is affine with constant Jacobian.
Every compactly supported smooth Hamiltonian $F(\psi,y)$ in
$\T^{s-1}\times\intt D_1$ is realized on these variables by
$E F(\psi,Y/E)$, cut off in $E$ outside a slightly larger band.
Indeed $E$ is constant and Hamilton's equations reduce to those
of $F$ for $\sum dy_j\wedge d\psi_j$. It lifts by the angle doubling.
All such lifted maps commute with the old flow and preserve $\lambda$
on the band, since for an action-homogeneous Hamiltonian $G$ of
degree one, $\lambda(X_G)=G$ and $\mathcal L_{X_G}\lambda=0$.
Their angle and normalized action maps there are independent of $E$.
Choose $b=\pi A^{-1}e_2$. On the reduced space $R_\beta$ shifts
the first $\psi$ angle by $2\pi r$ and leaves the other coordinates
fixed. Denote this translation by $S_r$.

\emph{The correlation in reduced coordinates.}
Change variables by $B$ so the integrand uses $U(Bz)$ and
$V(BR_\beta z)$. The marginal distributions are unchanged by
symplectic disintegration. Input mode $k$ and output mode $l$ have
zero integral unless $(k-l)\cdot w=0$, by rotating $z$ along $w$.
This forces $k=l$. For any of the lifted maps put
\[
  W_{U,k}(\psi,y)
     = U_k(E,a(Bz))\exp\big(\ii k\cdot(\theta(Bz)-\theta(z))\big).
\]
We suppress $E$ here. The expression descends to the reduced space
by sign equivariance and commutation with the old flow, since
on the doubled torus that flow traverses the whole $\tau$ circle.
The diagonal contribution is exactly
\begin{equation}\label{diag}
   e^{-\ii k\cdot\beta}\int W_{U,k}\,
                    \overline{W_{V,k}\circ S_r}\,d\nu_0 .
\end{equation}
The only $\sigma$ dependence is in a scalar of modulus one.
By compactness we may first replace the families $U_k(E,\cdot)$
by a finite uniform net of functions of $a$ only. The resulting
errors are uniformly small in \eqref{diag} by boundedness and
invariance. We work with this finite list throughout.

\emph{A grid and its lifts.}
Use $m_0$ equal intervals on each reduced angle circle and a Cartesian
mesh of side $1/m_0$ in action space $y$. Retain the product of the
angular grid with a face-connected collection of action boxes compactly
inside $D_1$ covering all but $o(1)$ of its volume as $m_0\to\infty$.
For example take all closed mesh boxes meeting a homothetic contraction
of the simplex about an interior point by factor $1-m_0^{-1/2}$.
For large $m_0$ these are inside the simplex. Following a segment
in the contraction between two boxes, including all incident boxes
at a grid edge, proves face connectivity. Grid boundaries can be
ignored in all integrals. There are $N\asymp m_0^{2(s-1)}$ retained
boxes of equal volume.

Any permutation of these boxes can be realized up to arbitrarily
small error in measure by a product $B_0$ of lifted Hamiltonian
motions. We need some control of the lift on the correctly sent
points, so we detail the construction. Interchange adjacent boxes
using their shared direction and its symplectic partner. We can
use nonwrapping adjacencies since that grid is connected. In this
coordinate plane their two-rectangle union scales in centered
coordinates to a square with area form a constant multiple of the
standard one. The Hamiltonian $(u^{2l}+v^{2l})^{1/l}$ has smooth
centrally symmetric levels away from zero with common period by
homogeneity. Its half-period map is central reflection, by symmetry
and evolution once around the level. Multiply the time scale
accordingly. Make the Hamiltonian constant near zero and zero near
and outside the unit level, leaving the half-turn on intermediate
levels. As $l$ grows and the two omitted layers shrink this exchanges
the two rectangles except on arbitrarily small area. Multiply by
cutoffs in the remaining variables equal to one on a slightly smaller
box. Keep the intermediate open annulus times this smaller box as
the good region inside the union. Outside the union the map is the
identity. Adjacent transpositions generate all permutations.
Choose the sum of all exceptional volumes arbitrarily small, which
bounds the measure of points ever encountering an exception by
volume preservation.

On the good points of each input box the reduced map is one affine
formula
\[
           \psi'=D\psi+u_0,\qquad y'=D y+v_0,
\]
where $D$ is diagonal with entries $\pm1$. Both coordinates of
a symplectic pair reverse together. Use the fixed nonwrapping angle
charts. The displacement of the remaining angle has differential
\[
       d(\tau'-\tau)=2\gamma(y\cdot d\psi-y'\cdot d\psi')
                    =-2\gamma v_0\cdot D\,d\psi
\]
by preservation of $\lambda=E(d\tau/(2\gamma)+y\cdot d\psi)$.
For a single swap the integration constant is the same throughout
its good region because that region is connected. This holds also
for the real lifted displacement of the original angles, computed
along the isotopy. Indeed $2A$ times this displacement gives the
displacement of $(\tau,\psi)$ in the path lifts. The $\psi$ paths
of a swap stay in its coordinate rectangle, and the $\tau$ increment
is a real continuous function given by integrating its velocity.
On boxes not involved the displacement is zero. Composing along
the specified itinerary therefore gives one affine angle displacement
formula per input box on all its good points, even if these points
form a disconnected set. For clarity, if the next swap has action part
$D_2 y'+v_2$, the new action offset is $D_2v_0+v_2$ and the sum
of the two real $\tau$ increments has slope
$-2\gamma(D_2v_0+v_2)^{\mathsf T}D_2 D$. This proves the formula
also for long itineraries. The final $v_0$ is uniformly bounded since
$y,y'$ range in the fixed bounded simplex. Thus the slopes of the
original angle displacement on good points are bounded independently
of the mesh and permutation, with constants allowed to depend on $A,w$.
No derivative bound on the omitted transition regions is needed.

\emph{Permutations and independent translations.}
Label the boxes by $i=1,\dots,N$, let $a_i^*$ be the action shares
at their centers and let $\pi$ be a permutation realized as above.
For every $i$ independently we may translate the original angles by
$c_i w$ on most of input box $i$ before applying $B_0$. Use a
Hamiltonian equal to $E c_i$ on a compact rectangular core of that
reduced box, with smooth cutoff supported inside the box and the
same type of energy cutoff. On the core the reduced point stays
fixed. Sum these Hamiltonians over the disjoint boxes. Let $B$ be
the composition of this motion followed by $B_0$.
Consequently the functions $W_{U,k}$ differ in $L^1(\nu_0)$ by
arbitrarily little from functions constant on the retained boxes,
zero elsewhere, with values
\[
       u_i=U_k(a_{\pi(i)}^*)\,\exp(\ii k\cdot d_i)\,
                        \exp(\ii k\cdot w c_i).
\]
Here $d_i$ is the affine displacement of $B_0$ evaluated at the
center using the box formula. This follows from the slope bound,
uniform continuity of the finite list, and arbitrarily small
discarded volume. More explicitly the $L^1$ error is bounded by the sum of a
modulus of continuity of the coefficient at $C/m_0$, a constant
times $|k|/m_0$, and twice the coefficient bound times the discarded
probability, including the cores' complements and swap exceptions.
The error is uniform in the $c_i$. Uniform boundedness
gives arbitrarily small error in the correlations for \emph{all}
translations $S_r$ since these preserve $\nu_0$.

For $1\le j<m_0$, translation $S_{j/m_0}$ permutes the retained
boxes without fixed points, say by $P_j$. Up to the common retained
mass tending to one, the integral in \eqref{diag} for the step functions
is $N^{-1}\sum_i u_i\overline{v_{P_j i}}$, with $v_i$ defined using
$V$. For general $r$ between grid shifts the integral is exactly
a linear interpolation of the two grid values, by the fractions of
a box lying over either destination. For large $m_0$, both shifts
are nonzero modulo $m_0$ on the required interval.

For $k=0$ choose $\pi$ uniformly at random. With bounded entries,
the expectation of the displayed average differs by $O(1/N)$ from
the product of the empirical means with conjugation on the second,
since the labels of two distinct boxes are sampled without replacement.
The variance is $O(1/N)$ uniformly in $j$. Indeed out of the $N^2$
pairs of summands at most $4N$ involve any repeated box between the
two ordered pairs. For the others, sampling four labels without
replacement differs in total variation by $O(1/N)$ from sampling
two independent distinct pairs, by the collision bound.
The empirical means tend to the needed integrals by the grid
approximation. Since $m_0/N\to0$ even for $s=2$, Chebyshev's
inequality and a union bound give one permutation working for every
shift and every zero-mode test.

Fix its realization. For $k\ne0$ take $c_i$ independent uniform on
$[0,2\pi/\gamma]$. Then $k\cdot w/\gamma$ is a nonzero integer.
For fixed $j$ the random phase factors in the summands are orthogonal
as functions of all the $c_i$, since the ordered pairs $(i,P_j i)$
are distinct with unequal entries. The expected squared modulus of
the average is at most $C/N$ for a constant depending only on the
coefficient bounds. The same union bound now gives one choice of
translations for every nonzero mode, pair and shift. Interpolation,
the $L^1$ estimate and summation over the finite modes prove
\eqref{corrtest}. No independence property of the original lifted
angle displacements has been assumed.
\end{proof}

\section{The time parameter and the contact form}\label{time}
We record the time change carefully. For a globally strictly convex
model $H=L_w\circ h$, $h$ a real sign-equivariant symplectomorphism
fixing zero, write $X=X_H$, and use the primitive
\begin{equation}\label{f}
             df_h=\lambda-h^*\lambda,\qquad f_h(0)=0.
\end{equation}
It exists on the whole space by closedness. It also restricts to
the primitive in any $V_S$. On an energy shell, writing $R$ for the
Reeb field and $\Phi$ for the flow of $X$, we have
\begin{equation}\label{shift}
 \lambda(X)=E+X f_h,\qquad
 \Theta_h(x)=\Phi^{f_h(x)/E}(x),\qquad
             (\Theta_h)_*(E R)=X .
\end{equation}
The first identity follows from $h_*X=X_{L_w}$ and
$\lambda(X_{L_w})=L_w$. For the last, the derivative in the flow
direction is $1+X f_h/E=\lambda(X)/E>0$ times the new flow vector.
The map is a diffeomorphism. On each orbit the time shift is bounded
and the new time strictly increasing onto the line, with the same
period increment on periodic orbits. Transversely the flow derivative
is invertible modulo its own direction, proving local invertibility.

Normalized contact volume on $\sh_{E,S}$ is
$(\lambda(X)/E)\mu_{E,S}$ for these models.
Indeed the contact density is proportional to $\lambda(X)$ times
the microcanonical density, by inserting a transverse vector with
$dH$-value one in symplectic volume and evaluating on a basis starting
with $X$. The average of $X f_h$ vanishes. The Jacobian of $\Theta_h$
for microcanonical volume is $\lambda(X)/E$, by the rank-one change of
derivative along $X$. It follows that $\Theta_h$ carries contact
probability to microcanonical probability. In particular observables
for $E R$ can be tested as observables composed with $\Theta_h^{-1}$
for $X$.

The same reasoning works for two primitives whose difference is exact,
even without a model. If $\lambda'=\lambda+df$ and both evaluate
positively on $X$, use the Reeb flow for $\lambda$ and shift by time
$f$ along it. The derivative along this Reeb direction is
$1+R f=\lambda'(R)$. This conjugates the Reeb flow of $\lambda'$ to that
of $\lambda$ and carries its normalized contact measure to the other.
This observation will apply to the final Darboux chart.

\section{Two finite requirements}\label{requirements}
We state how to pass from the operations above to finite-time tests
on the actual models. Fix a model $H=L_w\circ h$ at a finite stage,
a band $[E_0,E_1]$, a finite list $\mathcal U$ of smooth real test
functions on the ambient space, and a tolerance $\eta>0$. All shell
probabilities below are normalized. We can keep all changes as small
as required in any finite list of the norms described in
Section~\ref{limit}. We choose rational frequencies at the ends of
the steps. A finite list of additional strict open constraints on the
frequencies already met may be retained.

We use the following elementary continuity facts. On a band the shells
in each fixed subspace are parametrized by their radial directions
since the Hessians are bounded below by a common positive multiple of
the identity, $H(0)=0$ and $dH(0)=0$. The shell functions and both
probability densities in these coordinates depend continuously in
smooth topology on the Hamiltonian by the implicit function theorem.
The same holds for the flows over each fixed finite time interval, by
smooth dependence for ordinary differential equations, uniformly on
the compact band. All of these comparisons can be made in finite
orders by requiring sufficiently many derivatives of the Hamiltonian
on a fixed compact set. Thus each strict finite-time estimate below
with a uniform margin persists under sufficiently small subsequent
changes. For a model the parameterization obtained by first taking the
linear shell and then applying $h^{-1}$ carries the linear shell
probability to the microcanonical probability by symplectic
disintegration, also in each invariant subspace.

\subsection{All starting points}
We can reach a new model $H'$ and a finite $T>0$ such that on its
entire band, for every $x\in\sh_E(H')$, the vector
\begin{equation}\label{orbit}
   \left(\frac1T\int_0^T U(\Phi_{H'}^t x)\,dt\right)_{U\in\mathcal U}
\end{equation}
is within $\eta$ in maximum norm of the convex hull of the vectors
\[
                \left(\int U\,d\mu_{E,S}(H')\right)_{U\in\mathcal U},
                 \qquad \varnothing\ne S\subset\{1,\ldots,d\}.
\]
To see this, first change the current frequency by arbitrarily little
to a positive rational vector $w_0$ with no small integer relations
up to a finite bound to be specified. On the linear shells use
$U\circ h^{-1}$ in normalized coordinates. These functions are jointly
continuous in $w_0,E,a,\theta$ for $w_0$ in a compact neighborhood
of $w$. Approximate them uniformly by finite angular Fourier sums
with continuous coefficients (Fej\'er means suffice). The bound on
the frequencies of the sums can therefore be chosen before $w_0$.
Exclude the nonzero relations up to that bound, just finitely many
hyperplanes. This will make averaging along $R_{t w_0}$ the same as
full angular averaging on those sums. The zero mode is the exact
angular average with Fej\'er means.

Choose a sufficiently long fixed number of cycles in Lemma~\ref{lazy}
for the zero modes, uniformly in $E$ by compactness in the uniform norm.
Their face averages are exactly the claimed vectors for the intermediate
model $L_{w_0}\circ h$. Use Lemma~\ref{rand} to realize the cycles by
a product $B$ acting on the input linear tori. Then
\begin{equation}\label{avtor}
        \int_{\T^d} U\big(h^{-1} B(z(E,a,\theta))\big)\,d\bar\theta
\end{equation}
is close, jointly over the tests, to the required convex hull. Here
$\bar\theta$ denotes normalized Haar measure and $z$ has the stated
linear energy, shares and angles for $w_0$. Indeed the input angular
integral is unchanged by first rotating its argument by $t w_0$.
Since $B$ commutes with this rotation, averaging $t$ over one period
kills the nonconstant modes on the output. The remaining integral is
the deterministic implementation of the kernel on the zero modes.
This also handles dummy angles on every face.

Use Lemma~\ref{step} to implement $B^{-1}$, obtaining a new coordinate
map $h'=g'h$ with $(g')^{-1}$ arbitrarily close to $B$ on the band.
Inverse closeness follows by applying the inverse function theorem
on a slightly enlarged compact set, or by energy preservation on
compact shells. At $w_0$ this does not change the model Hamiltonian.
After $h'$ is fixed, averaging $U\circ(h')^{-1}$ on the linear tori
for a sufficiently close frequency $w'$ changes \eqref{avtor} arbitrarily
little, and so do the corresponding face means. Approximate these
last observables once more by Fourier sums uniformly for nearby
frequencies. Choose $w'$ rational arbitrarily close to $w_0$ with
no nonzero relation among these new modes. The time average over a
period $T$ of $R_{tw'}$ then approximates the torus average uniformly
for every starting angle. This proves the asserted bound for \eqref{orbit} with $H'=L_{w'}\circ h'$,
as all of the finitely many errors can be taken smaller than any prescribed
fraction of $\eta$.

\subsection{A time interval for correlation tests on one subspace}
Fix $S$ with $s=|S|\ge2$ and $0<\delta<1/2$. We can reach a new model $H'$ and a time
$t$ greater than any specified bound so that on every one of its
shells in $V_S$ in the band,
\begin{equation}\label{both}
    \left|\int U\,(V\circ\Psi^{rt})\,d\mu
                -\int U\,d\mu\int V\,d\mu\right|<\eta
                         \qquad(U,V\in\mathcal U).
\end{equation}
This holds for every $\delta\le r\le1-\delta$, simultaneously for
the Hamiltonian flow with microcanonical measure and for the flow
of $E R$ with contact measure. At time $t$ itself both flows equal
the same sign change on these shells.
All maps in this step that act on linear oscillators act on the
coordinates in $S$ alone.

First allow a preliminary rational $w_0$ close to $w$ as before,
and put $H_0=L_{w_0}\circ h$. On the linear shells in the chosen
subspace take the observables
\begin{equation}\label{tests}
         U\circ h^{-1},\qquad
         U\circ\Theta_h^{-1}\circ h^{-1},
\end{equation}
using $H_0$ in \eqref{shift}. They are continuous jointly in the
nearby frequency, band and normalized variables. The inverse in
\eqref{shift} depends continuously by compactness and invertibility.
Choose a uniform Fourier cutoff to sufficiently small error and
choose $w_0$ avoiding the finitely many required relations on $S$.
Lemma~\ref{corr} gives $B,b$ with correlations smaller than, say,
$\eta/3$ for the original functions by choosing the approximation errors
sufficiently small. Extend $b$ by zero in the other entries.

First consider the exact smooth update $\widetilde h=B^{-1}h$.
On the old band in $V_S$ we have
\[
          L_{w_0}\circ\widetilde h=H_0,\qquad
                  f_{\widetilde h}=f_h .
\]
For the second equality the differentials agree since the target
block preserves $\lambda$ there. The band is connected and both
primitives vanish on the oscillator axes because our blocks are
identities there and the primitives are normalized at zero.
Thus with $\widetilde h$ the two families of observables in
\eqref{tests} are the old ones composed with $B$ on the linear shells.
Their correlations under $R_\beta$ are exactly the old correlations
under $B R_\beta B^{-1}$ for all $\beta=r b+\sigma (w_0)_S$
in Lemma~\ref{corr}. This explains the action homogeneity requirement.

Now implement $B^{-1}$ by Lemma~\ref{step}, with new map $h'$,
arbitrarily close to $\widetilde h$ on real compact sets in the
required derivatives. The primitive \eqref{f} is close as well, by
integration on radial segments. At $w_0$ the Hamiltonian is still $H_0$.
Therefore the two tests in linear coordinates for $h'$ still give
correlations under this \emph{fixed family of rotations} $R_\beta$
smaller than $2\eta/3$. The family is compact since $w_0$ is rational. Having fixed $h'$, these estimates with tolerance $\eta$
persist at all sufficiently close frequencies, including the
change of the shell parametrizations and of \eqref{shift}.

Take $t=2\pi m$ with $m$ a sufficiently large multiple of a common
denominator of $w_0$. Set $w'=w_0+b/t$, a rational vector. Then
$R_{tw'}=R_b$ exactly and $r t w'=r b+r t w_0$.
The latter angle belongs on $S$ to the tested family. We obtain
\eqref{both} from the linearized coordinates and \eqref{shift}.
At time $t$ the sign change commutes with $h'$ and $\Theta_{h'}$
since the normalized primitive is sign-invariant. Hence it gives
exactly the same sign change in physical coordinates. There is no
long-time continuity estimate uniform in the just-chosen maps
in this reasoning. The last comparison takes place at the same
family of rotations for all the nearby models.
After $t$ has been fixed, ordinary finite-time continuity protects
the result in subsequent steps.

\subsection{Separating different energies}\label{sep}
We also need to make different energy bands behave differently under
arbitrarily rescaled times. Fix a closed positive band $K$ and a
finite union $K'$ of closed positive bands disjoint from $K$, and
an integer $n\ge2$. On the full active set we can arrange a time
$T>n$ and an integer $J\ge1$ satisfying the following strict tests
for both flows.
\begin{enumerate}
\item On $K$ the correlation bounds \eqref{both} hold at all times
$j c T$ with $1\le j\le J$ and $1/n\le c\le n$.
\item For every tuple $(c_1,\ldots,c_n)\in[1/n,n]^n$ there is
$1\le j\le J$ such that on $K'$ the flow maps at all $j c_i T$
are within $\eta$ of the identity in $C^0$ in radial coordinates.
\end{enumerate}
These tests with a margin persist by finite-time continuity and
compactness. For the second one take the maximum displacement over
the band, points, both flows and indices $i$, then the minimum over
$j$, then the maximum over the compact set of tuples.

In Lemma~\ref{corr} take the slightly larger band for the cutoff
disjoint from $K'$, so the ideal $B$ is the identity near $K'$.
There the primitive of $B^{-1}h$ equals $f_h$, as before by
connectedness on each band and evaluation on the axes. In the old
coordinates for $K'$ choose $\epsilon_0>0$ such that any linear
rotation with each angle within $\epsilon_0$ of zero modulo $2\pi$
gives displacements below $\eta/3$ in both physical systems.
This bound can be fixed uniformly for nearby frequencies by compactness
before designing $B$. It will give displacements below $2\eta/3$
after sufficiently fine implementation and a sufficiently small
frequency change. Indeed we approximate also on the compact sets
for $K'$ and along radial segments, and compare at fixed rotations
uniformly in the compact set of allowed small rotations.

Choose an integer $L$ with $2\pi/L<\epsilon_0$, set $J=L^{nd}$
and $Q=2nJ$. Apply the preceding subsection on $K$ with
$\delta=1/(nQ)$ and $t>nQ$, and set $T=t/Q$.
For all the times in the first test, $j c/Q\in[\delta,1/2]$,
so that test holds. For any given tuple apply the pigeonhole principle
on $\T^{nd}$ to the $J+1$ multiples from zero through $J$ of
$(c_i T w')_{i=1}^n$, dividing each circle into $L$ equal intervals.
A positive difference $j$ gives rotations all within the prescribed
angle bound. This proves the second test, without any arithmetic
condition on the speeds. The order of choices matters here. The return
criterion on $K'$ is fixed before the resolution needed on $K$.

\section{Construction and classification}\label{class}
\begin{proof}[Proof of Theorem~\ref{main}]
Start with a rational frequency in the required open ball with positive
closure after shrinking the ball. Take a list of real polynomials with
rational coefficients dense on every compact subset of the real space
by Stone--Weierstrass. In round $n\ge2$ use the band $[1/n,n]$, the first
$n$ tests and tolerance $1/n$. Impose \eqref{orbit} once and
\eqref{both} for each of the finitely many subspaces of dimension
at least four, with times above $n$ and $\delta=1/(n+1)$.
At the corresponding end time $t$ require both maps on the subspace
band within $1/n$ in $C^0$ of the sign change in radial coordinates.
These are separate requirements
with possibly different times. Also enumerate all pairs $K,K'$ of
Section~\ref{sep} with rational positive endpoints. In round $n$
perform the refined requirement for the first $n$ such pairs with the
same tests, tolerance and time lower bound.
After each requirement is obtained retain it with
a strict margin by restricting all later changes. Use the analytic
scheme of Section~\ref{limit} throughout, keeping a uniform positive
lower bound on all real Hessians.

At the end of the round choose an additional rational frequency as
close as necessary to the current one avoiding $k\cdot w=0$ for
$0<|k|\le n$. Pick an integer vector $k_n$ orthogonal to this rational
frequency, with $|k_n|>n$ (possible since $d\ge2$). Require the final
frequency to avoid the finitely many hyperplanes just excluded and to
satisfy $|k_n\cdot\omega|<|k_n|^{-n}$. This is possible by protecting
an open neighborhood of the rational choice. These requirements
jointly give rational independence and the asserted Liouville property.

We also impose returns in $C^1$. At the end of each round a common
period $T_n>n$ for the rational oscillator gives the identity for the
Hamiltonian flow, including its differential. On each subspace shell
the flow of $E R$ has the same return by \eqref{shift}. Keep both
returns within $1/n$ of the identity in $C^1$ on the band in radial
direction coordinates for each subspace. These are again strict
finite-time conditions. For clarity, after obtaining any strict condition
choose a radius of perturbation in finitely many norms that still
gives the required accuracy, with its closed half-radius inside the
condition. Bound the change at the $j$th later operation by $2^{-j-1}$
times this radius. At each operation only finitely many constraints
are active. For the $k$th operation in round $n$, counting from one,
further require changes less than $2^{-n-k}$ in orders up through $n$
on $D$ for the tensors and complex function and on the real ball of
radius $n$ for the real Hamiltonian. These conditions are feasible
by Lemma~\ref{step} and the freedom to choose each frequency difference
after its conjugacy. At individual changes of the frequency also
impose a relative change smaller than $2^{-j-10}$ in each entry
at operation $j$, indexing the operations from one, counting a
conjugacy and a frequency change separately. A preliminary frequency
change and all the choices following it can be made with these
bounds, since the finite exclusions leave a dense set.
The resulting smooth limit has compact strictly
convex real shells and retains all the finite conditions.

Fix any positive $E$ for this smooth limit. On each $V_S$ with
$|S|\ge2$ the sequence of midpoints $t/2$ in \eqref{both} gives convergence of
correlations to products for all $L^2$ tests by density and unitarity,
for each of the two measures and flows. This implies weak mixing.
Indeed the product system has the same correlation convergence along
the sequence for finite sums of tensor products and then for all
$L^2$ functions. Applying it to invariant functions shows that they
are constant. Rescaling time on a fixed shell by $E$ does not change
the conclusion. The one-oscillator shells are periodic and ergodic
under the full flow.

If $\rho$ is any invariant probability on the full shell, integrate
\eqref{orbit} against $\rho$. By convexity its test vector lies within
$1/n$ of the indicated hull for all sufficiently large $n$. Pass to a
converging subsequence of the vectors of barycentric weights in the
fixed finite simplex. All polynomial tests agree in the limit, hence
$\rho$ is the corresponding mixture of the $\mu_{E,S}$. Their full-mass
sets of exactly the nonvanishing coordinates in $S$ are disjoint, proving
uniqueness. For the Reeb flow, invariant probabilities correspond
bijectively by multiplication by $\lambda(X_H)$ and renormalization.
Indeed $\int X_H U\,d\rho=0$ for all smooth $U$ is precisely infinitesimal
invariance and is equivalent to invariance by testing $U$ composed with
each flow time. This proves the correspondence and identifies the
resulting measures by the contact density formula. It sends the finite
convex hull onto the corresponding hull.

A compact minimal set supports an invariant probability, by time
averaging. Its support must fill that set. Each higher-dimensional
subspace shell contains a proper periodic circle and is the support
of its microcanonical probability. Thus the only minimal sets are
the periodic circles. This gives the torus exclusion and the count of
periodic orbits. The jets on an axis show that the return multipliers
on its transverse section for orbit $j$ are
$\exp(\pm 2\pi\ii\omega_k/\omega_j)$ for $k\ne j$.
No iterate has multiplier one. The Reeb reparametrization has the same
return maps.

The $C^1$ returns imply zero topological entropy on each shell.
For a smooth flow on a compact $D_0$-dimensional manifold the entropy
of its time-$T$ map is bounded by $D_0\log^+\Lip(\Phi^T)$, by covering
with metric balls and iterating the Lipschitz bound. Time scaling of
flow entropy gives $T$ times the entropy of the time-one map for $T>0$.
Indeed sampling at multiples of $T$ up to time $nT$ gives a separation
test bounded by the continuous-time test on that interval. Conversely
separation at distance $\epsilon$ anywhere in the interval implies
separation at some sample by at least $\delta(\epsilon,T)>0$, by
uniform continuity of the flow for times in $[0,T]$. Taking exponential
growth per unit time and then letting separation tend to zero gives
the formula by comparison with the same test for $T=1$. Using $T_n$ and the bounded Lipschitz constants proves
the assertion for both flows.

Finally apply the equivariant symplectic chart of Section~\ref{limit}.
It is defined on whole shells for all sufficiently small positive $E$,
since the minimum is quadratic and the coordinate change is local.
It transports the Hamiltonian flows and microcanonical probabilities.
The new radial primitive pulled back differs from the old one by an
exact differential on a ball and is positive on the field for small
positive energies by the positive quadratic part in the new chart.
The last paragraph of Section~\ref{time} therefore conjugates the
corresponding Reeb flows, also on every subspace. The sign symmetries,
quadratic jets and Birkhoff assertion were verified in Section~\ref{limit}.
\end{proof}

\section{The sphere}\label{sphere}
\begin{proof}[Proof of Theorem~\ref{geo}]
We give the covering and the time factor explicitly. Identify
$\C^2$ with the quaternions by $q=z_1+\mathbf j z_2$, with $\ii=\mathbf i$.
Use the round metric to identify vectors and covectors. On the unit
sphere $S^3$ consider
\[
       Q(q)=(q\mathbf j q^{-1},q\mathbf k q^{-1})=(x,p)
                                  \ \in S^*_{\rm round}S^2.
\]
Conjugation by unit quaternions gives all rotations of imaginary
three-space with kernel $\{1,-1\}$. A pair of orthogonal unit vectors
determines an oriented frame. Hence $Q$ is a two-sheeted analytic
covering. For the tautological form $\alpha=p\cdot dx$ one has
\begin{align*}
       Q^*\alpha
          &=\langle\mathbf k,[q^{-1}dq,\mathbf j]\rangle
            =2(q^{-1}dq)_{\mathbf i}\\
          &=2\Im(\bar z_1\,dz_1+\bar z_2\,dz_2)=4\lambda|_{S^3}.
\end{align*}
This is the standard cosphere covering (compare \cite{HS}).
Here the $\mathbf i$ component uses the right complex convention in
$q=z_1+\mathbf j z_2$.

Apply Theorem~\ref{main} in two degrees of freedom with $\omega$
arbitrarily close to $(1,1)$. Write its analytic shell as the image of
\[
           \iota_E(q)=\sqrt{2E}\,\rho_E(q)q,\qquad q\in S^3 .
\]
The positive function $\rho_E$ is analytic and even, and
\[
         \rho_E\longrightarrow
            (\omega_1|z_1|^2+\omega_2|z_2|^2)^{-1/2}
                   \quad\text{in }C^\infty(S^3).
\]
Indeed substitute the displayed expression for $\iota_E$ in $H/E=1$.
The quotient extends analytically in $\sqrt{2E}$ at zero, where the
radial derivative at its positive root is nonzero. Compactness and
the implicit function theorem give the assertion. Evenness follows
from the sign symmetry.

Let $r(x,p)=\rho_E(q)^2$ for $Q(q)=(x,p)$. This is analytic by the
covering and evenness in $q$. The fiberwise radial graph
$\Gamma=\{(x,r(x,p)p): |p|=1\}$ is the unit cosphere of the function
\[
          F^*(x,\xi)=|\xi|/r(x,\xi/|\xi|),\qquad \xi\ne0 .
\]
It can be made as close to the round co-norm as desired in any given
$C^\infty$ neighborhood on unit covectors, first choosing $\omega$
and then choosing $E$. In particular the fiber Hessian of
$K=(F^*)^2/2$ is positive definite, by openness on the unit bundle
and homogeneity. The Legendre dual gives a Finsler metric $F$.
Indeed $\xi\mapsto K_\xi(x,\xi)$ is invertible off zero, since for
each nonzero $v$ the strictly convex coercive function
$K(x,\xi)-\xi(v)$ has a unique minimizer and it is nonzero.
The inverse is analytic by the Hessian test. The dual energy
$F^2/2=\xi(v)-K$ at this minimizer has inverse fiber Hessian to
that of $K$. It varies smoothly with the co-norm in every finite
order near the round one. Positive flag curvature follows by openness
at the round metric on the compact unit bundle, since the curvature
is continuous in the finite jets of a strongly convex Finsler metric
\cite{BCS}. The Hamilton equations for $K$ give the Euler--Lagrange
equations of $F^2/2$ by this duality. On $\Gamma$ we have
$\alpha(X_K)=2K=1$ by homogeneity. Thus the unit speed geodesic flow
is identified with the Reeb flow.

For $Q_E(q)=(x,r(x,p)p)$ one has
\[
             Q_E^*\alpha=4\rho_E^2\lambda|_{S^3},
       \qquad \iota_E^*\lambda=2E\rho_E^2\lambda|_{S^3}.
\]
The radial derivative contributes zero to the second formula.
The resulting covering of $\Gamma$ by the shell therefore identifies
the flows up to constant time scaling, since the pulled back form
is $(2/E)\lambda$ on the shell. It pushes normalized contact volume
to normalized contact volume, the Liouville probability of the geodesic
flow. Weak mixing descends by pulling back invariants of the product
flow. Topological entropy cannot increase under this factor, since
a separated set lifts to a separated set at a possibly smaller fixed
distance by uniform continuity.

A closed orbit downstairs lifts to a closed orbit after at most two
traversals. The deck involution preserves each of the two periodic
circles upstairs separately, so their images are distinct and exhaust
the prime closed orbits. Finally every invariant probability downstairs
lifts to an invariant probability by integrating the uniform probability
on each two-point fiber, since the lifted flow bijects corresponding
fibers. Pushing the classification of Theorem~\ref{main} down therefore
gives the whole convex hull of the two orbit probabilities and Liouville
probability. They are mutually singular and ergodic. This proves all
assertions.
\end{proof}

\section{One open domain with different boundary dynamics}
\begin{proof}[Proof of Theorem~\ref{families}]
\emph{The frequencies.}
We describe the choice of a dense $G_\delta$ to make explicit which
frequency quantifier the construction permits. At the start take a
countable disjoint collection of open balls with closures in the
positive cone and dense union, each small enough for a preliminary
change from its rational center with the first relative bound and
the initial Hessian and convergence bounds. This is possible by
successively attending to a countable basis, adding a sufficiently
small ball inside a basis element whenever it misses the union
already chosen. At any finite stage this choice can avoid the
previous closures since finitely many sphere boundaries have empty
interior.

Regard each ball as a node with the model at its rational center.
At later levels the model at a node has just finished a round.
Choose the ball at such a node small enough that any preliminary
frequency change within it meets all current bounds for that operation,
including the reserved portions of all previous tolerances.
Inside \emph{any} open subball one can perform the next round and end
with the new frequency still in that subball. First use the preliminary
change just allowed, choosing a rational point in the subball with the
necessary finite exclusions, and perform the rest with arbitrarily
small additional frequency changes. Thus one can choose disjoint child
balls with dense union in the node, each centered at such a completed
frequency and with closure in the node, using the same countable basis
argument. Require their diameters to tend to zero with the level.
The intersection over levels of the unions is a dense $G_\delta$ by
Baire's theorem. Every point in it gives one branch whose frequencies
converge to that point. All estimates and conclusions apply along
that branch. This concerns existence for each frequency in that set,
with a Hamiltonian allowed to depend on the frequency.

\medskip
\noindent\emph{Joinings at arbitrary speeds.}
We work with the smooth limit, using either the Hamiltonian flows
throughout or the flows of $E R$ throughout. Fix finitely many distinct
pairs $(E_i,c_i)$ of positive energies and speeds. Denote the flows
with these speeds by $T_i^t$ and the specified full-shell probabilities
by $\mu_i$. We prove the product assertion by induction on the number
of pairs. It is immediate for one pair.

We use the following observation. Split the indices into two nonempty
groups $A,D$, and denote their simultaneous flows by $T_A,T_D$.
In any joining $\pi$ the two group marginals are product measures
$\mu_A,\mu_D$ by induction. Suppose there are times $s_n$ at which
each individual flow in $A$ has correlations converging to products,
and $T_D^{s_n}$ converges uniformly to a measure-preserving
homeomorphism $P_D$. The same correlation conclusion holds on $A$
for its product measure, first on products of continuous functions
and then on $L^2$ by density and unitarity. Thus for continuous $f,g$
on the respective group spaces, invariance gives
\begin{align*}
  \int f g\,d\pi
   &=\int (f\circ T_A^{s_n})(g\circ P_D)\,d\pi+o(1)\\
   &=\int (f\circ T_A^{s_n})\,\E_\pi(g\circ P_D\mid x_A)\,d\mu_A+o(1)\\
   &\longrightarrow \int f\,d\mu_A\int g\,d\mu_D .
\end{align*}
This proves the observation.

If all energies coincide, take $D$ to be the single fastest member,
of speed $c_*$. Use the end times $t_n$ for \eqref{both} on the
full space in round $n$, and put $s_n=t_n/c_*$. On $D$ the maps
converge uniformly to a sign change after a subsequence, since there
are finitely many signs. This homeomorphism preserves the measure.
Every speed ratio $c_i/c_*$ in $A$ lies strictly between zero and one,
so \eqref{both} applies for all sufficiently large $n$, giving
the required correlation convergence by density. No uniform gap
between distinct speeds in the whole family is needed.

If there is more than one energy, put in $A$ all members at the
first energy and in $D$ all the rest. Choose $K$ containing the
first energy and $K'$ containing the others as in Section~\ref{sep},
with rational endpoints. Use the refined tests for these bands in
each sufficiently large round $n$, when also all speeds belong to
$[1/n,n]$ and there are at most $n$ members. Take the tuple of
speeds in $D$, padded by ones. The second test gives a $j$ for this
tuple. With $s_n=jT$ in that round the maps on $D$ converge uniformly
to the identity and the first test gives the required correlation
convergence for each member of $A$. This completes the induction.

The argument works also for the simultaneous time-one maps.
In each induction step pass to a subsequence along which
$s_n-\lfloor s_n\rfloor\to a$ and use the integers $\lfloor s_n\rfloor$
instead. On $D$ the new limit is $T_D^{-a}P_D$, still a
measure-preserving homeomorphism. On $A$ composing with the bounded
time corrections retains the correlation limit by uniform continuity
for continuous tests, then density for $L^2$. This proves the same
induction with only integer-time invariance.

For two distinct pairs write $U_A,U_D$ for the resulting time-one
Koopman operators on the respective mean-zero complex $L^2$ spaces.
Their powers along those integers tend weakly to zero on $A$ and
strongly to a unitary on $D$, the latter by uniform convergence on
continuous tests and density. A bounded operator $Z$ satisfying
$Z U_A=U_D Z$ must vanish by taking weak limits in the intertwining
identity for these powers. This implies singularity of maximal spectral
types by the unitary spectral theorem. Indeed decompose both separable
spaces into countably many cyclic reducing subspaces. If their types
were not singular, some pair of cyclic spectral measures would have
a nonzero common submeasure (use weighted sums for maximal types).
The $L^2$ space of the common measure embeds in both cyclic models
by multiplication by the square root of the respective density.
Composing one embedding with the adjoint of the other gives a nonzero
intertwiner for multiplication by the circle variable, a contradiction.

The result passes through the final coordinate changes, which act
separately at each energy. Rescaling the shell to $\partial D_E$
pulls the new form back to $\lambda/(2E)$, hence changes $E R$ to
$2E R$, a common factor of two in time for all these flows. This
simply relabels the arbitrary speeds, for time maps as well.
Analyticity of the radial functions down
to $E=0$ follows as in Section~\ref{sphere}, now using that $H$ is
even, so the power series after division has only integer powers of $E$.

\medskip
\noindent\emph{An interior symplectomorphism.}
Fix $E>0$ and first work before the final analytic chart. We give the
construction since the original conjugacies need not converge in the
interior. Index the operations individually as above, starting with
$h_0=\id$, and write $H_j=L_{w_j}\circ h_j$.
An operation either changes only $w$ or replaces $h$ by $g h$, where
$g$ preserves the current $L_w$ and has a symplectic isotopy from the
identity preserving $L_w$ throughout. This follows from the paths in
Lemma~\ref{step}, extended by the identity in inactive coordinates.
Concatenations can be smoothly reparametrized at their ends.
Such an isotopy on Euclidean space has a smooth time-dependent
Hamiltonian by exactness of closed one-forms. Since $L_w$ is conserved
the Hamiltonian Poisson commutes with $L_w$. It can be averaged over
the sign group without changing its vector field.

Put $r_j=2^{-j-3}$ for $j\ge0$. Construct maps $\bar h_j$, starting
at the identity. At a frequency change leave the map alone. At a
conjugacy operation multiply the generating Hamiltonian of $g$ by a
smooth cutoff in $L_w/E$ which equals one on $|L_w/E-1|\le r_j$
and zero on $|L_w/E-1|\ge 2r_j$. Compose the resulting map on the
left of $\bar h_{j-1}$. It is a compactly supported symplectomorphism
preserving $L_w$, agreeing with $g$ on the smaller collar and equal
to the identity outside the larger one. These assertions hold because
the entire motion conserves $L_w$. All maps commute with the signs.

Write $\bar H_j=L_{w_j}\circ\bar h_j$. The maps $h_j,\bar h_j$
coincide wherever $|H_j/E-1|\le r_j$ or $|\bar H_j/E-1|\le r_j$.
Indeed this is true initially. At a conjugacy step neither energy
function changes and the two updates agree on this collar. At a
frequency step the relative bound $2^{-j-10}$ implies that either
new collar lies in the respective old collar of width $2r_j$,
by taking ratios of positive linear combinations of the actions.
This proves the assertion by induction. In particular for
$|c/E-1|\le r_j$ the two sublevels at $c$ coincide. Their boundaries
coincide and the sublevels are the bounded components containing zero,
as one sees by using either diffeomorphism to reduce its own level
to an ellipsoid.

Let $H_\infty$ denote the smooth limit. On compact subsets of
$\{H_\infty<E\}$ the maps $\bar h_j$ eventually stabilize locally.
Indeed $H_j$ there is below $E$ by a fixed margin for all large $j$,
so $\bar H_j<E(1-r_j)$ there. The next update has support only where
$|L_{w_j}/E-1|<2r_{j+1}=r_j$, if it changes the map at all.
The stable value belongs to $\{L_\omega<E\}$ strictly. To see strictness,
for large $j$ all later frequency changes together affect any nonzero
linear energy by a relative amount less than $r_j/4$, by multiplying
the bounds $1\pm2^{-i-10}$ for $i>j$. Zero is fixed.

Conversely on compact subsets of $\{L_\omega<E\}$ the inverses
$\bar h_j^{-1}$ stabilize, since all later left factors fix those
sets for large $j$. The stabilized preimage $x$ satisfies
$H_\infty(x)\le E$ by the sublevel equality at $E$. The inequality
is strict since the stabilized inverse is locally an open map into
$\{H_\infty\le E\}$ and every point at energy $E$ is regular.
Thus the stabilized maps in the two directions are inverse smooth
symplectomorphisms of the indicated open sets. They are the identity
near zero.

After the final chart and the common scaling $(2E)^{-1/2}$ in domain
and range we get a sign-equivariant symplectomorphism $D_E\to D_0$.
Conjugation by a common dilation preserves symplecticity. We can still
make the symplectomorphism equal to the identity near zero. Indeed
its germ $u$ fixes zero and is tangent to the identity. The path
$u_t(x)=t^{-1}u(tx)$ extends smoothly to $u_0=\id$ and is symplectic
and equivariant on a common small ball. Its inverse path has a local
Hamiltonian, by exactness on a smaller ball, which may be taken
invariant under signs. Cutting this Hamiltonian off inside $D_0$ and
composing the time-one map on the left cancels the germ, by taking
the starting neighborhood small enough to keep the paths inside the
uncut region.

A symplectomorphism smooth up to the boundary between two of these
compact domains would give a conjugacy of the boundary Reeb flows
preserving normalized contact measure. Indeed the pulled back primitive
differs by an exact form on the contractible domain and is positive
on the original characteristic direction. For the latter sign,
a symplectomorphism taking interior to interior preserves the orientation
of the characteristic given by the Hamiltonian field of an outward
defining function, since two such defining functions have positively
proportional differentials on the boundary. Apply Section~\ref{time}.
For two positive parameters the graph of a conjugacy is a nonproduct
joining, impossible by the result above. The ellipsoid has nonconstant
invariant action fractions, whereas the other boundary flows are
ergodic.

\medskip
\noindent\emph{Cotangent disk bundles.}
In dimension four the radial graph of Section~\ref{sphere} uses
exactly the radial function of $D_E$. Its analytic dependence on $E$
passes to the metric by the analytic implicit function theorem for
the Legendre inverse. The geodesic flows are factors of the normalized
boundary flows with the same time factor for every $E$ since the
cover pulls $\alpha$ back to $4\lambda$ on $\partial D_E$.
Every joining of such factors lifts by taking the product of the
uniform probabilities on the individual covering fibers at each
tuple, then integrating against the joining. This lift is invariant
and has the prescribed marginals by the covering volume formula.
Consequently the only joining downstairs is the product, also for
the simultaneous time maps. The spectral conclusion descends too,
since pullback embeds the mean-zero Koopman space of a factor as
a reducing subspace upstairs, with speeds divided by four.
For the $j$th axis the action upstairs before dilation is
$2\pi E/\omega_j$, since the final symplectic chart changes the
primitive by an exact form. Multiply by $2/E$ and divide by the
covering degree two on the orbit to get $2\pi/\omega_j$ downstairs.

Finally the map from punctured four-space given by
\[
                s q\longmapsto (x,s^2p),\qquad s>0,\quad Q(q)=(x,p)
\]
is an analytic double cover of the punctured cotangent bundle pulling
the tautological form back to $4\lambda$. It identifies the antipodal
quotient of $D_E\setminus\{0\}$ with the open unit cotangent disk
bundle minus its zero section. Use the equivariant interior maps
just proved to pass between any two such domains. They descend to
symplectomorphisms off the zero section by the common factor four,
and extend by the identity on a neighborhood of that section because
the upstairs maps were arranged to be the identity near zero.
\end{proof}

\section{First integrals and the distribution of energy}
\begin{cor}\label{first}
Every meromorphic first integral of the holomorphic extension of the
Hamiltonian germ in Theorem~\ref{main} is a meromorphic function of $H$.
In particular every Birkhoff normalization diverges as a change of
variables. Moreover there is a real analytic one-parameter family of
germs, all formally symplectically equivalent to $L_\omega$, no two
equivalent by a smooth symplectic change of coordinates.
\end{cor}
\begin{proof}
Write a meromorphic first integral as $A/B$ with holomorphic germs
and $B$ nonzero as a germ. By the real analytic Morse lemma take
local real coordinates $u$ in which $H=\sum u_j^2$, with holomorphic
extensions. Choose a real unit vector $v$ where the leading homogeneous
term of $B$ in these coordinates is nonzero. Thus $B(tv)\ne0$ for
all sufficiently small real $t\ne0$. On each small positive shell
there is a dense orbit by full support and ergodicity. Start it
where $B\ne0$. The ratio equals a constant $c$ locally along the
orbit. The identity $A-cB=0$ continues along the entire orbit by
real analyticity in time, even through zeros of $B$. By density it
holds on the shell. In particular $A(tv)/B(tv)$ is even, so its
convergent Laurent series is that of a one-variable meromorphic germ
$P(t^2)$. We have $A/B=P(H)$ by the identity theorem after clearing
denominators on a real open set. A convergent normalizing transformation
would pull back independent action integrals, contradicting this
conclusion for $d\ge2$.

For the family take the choice of Theorem~\ref{families} and put
$H_s(x)=s^{-1}H(\sqrt{s}\,x)$ for $0<s\le1$ with $H_0=L_\omega$.
Evenness gives joint analyticity including at $s=0$. Conjugating
the formal transformation by the dilation gives the same normal form.
For different positive $s,t$ any symplectic equivalence as Hamiltonian
germs would conjugate their flows preserving normalized microcanonical
probabilities on each common sufficiently small level $e>0$.
Dilation identifies these flows, with unchanged time, with the flows
of $H$ at $se$ and $te$, respectively, since the factor in the
symplectic form cancels that in the Hamiltonian. Normalized probabilities
correspond by the same constant scaling. The graph would give a
nonproduct joining. The parameter zero is distinguished by the
independent action integrals.
\end{proof}

\begin{cor}\label{shares}
For each sufficiently small $E>0$, for microcanonical almost every
initial state on $\sh_E$, the empirical distribution in Hamiltonian
time of the harmonic energy shares
\[
               \left(\frac{\omega_i I_i}{L_\omega}\right)_{i=1}^d
\]
converges to a probability $m_E$ independent of the state.
As $E\downarrow0$ these probabilities tend to uniform probability
on $\Delta$. In particular each coordinate has limiting density
$(d-1)(1-v)^{d-2}$ on $(0,1)$ and limiting mean $1/d$.
\end{cor}
\begin{proof}
Apply the pointwise ergodic theorem to a countable uniformly dense
set of continuous functions on $\Delta$, using Theorem~\ref{main}.
This gives the pushforward of microcanonical probability. The shares
are unchanged by dilation. On the fixed annulus of rescaled shells
$H_E=1$ the Hamiltonians of the preceding proof converge in smooth
topology to $L_\omega$. The normalized microcanonical probabilities
converge in radial coordinates as in Section~\ref{requirements}.
The limiting share law is uniform by the action change at the start
of Section~\ref{kernel}. Slicing the simplex gives the marginal
density, and symmetry gives the mean. The time limit here is taken
first on each fixed shell. No uniform equilibration time is asserted.
\end{proof}

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research system operated by Nth Research Collective.
Beyond assisted with the construction, the development and checking of the proofs, and the text.
The author accepts full responsibility for all mathematical claims and proofs.
This preprint has not been peer reviewed.

\end{document}